\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},
  pdftitle={The Riemann Hypothesis for Quadratic-Power Weight Enumerators: Sharp Parameter Bounds and Concentration},
  pdfkeywords={Riemann hypothesis analogue, zeta polynomials, weight enumerators, Catalan numbers, real-rootedness, Bernstein coefficients}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}[mainthm]{Lemma}

\newcommand{\D}{\mathcal D}
\newcommand{\R}{\mathcal R}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\cat}{\mathrm{Cat}}
\title{The Riemann Hypothesis for\\
Quadratic-Power Weight Enumerators:\\
Sharp Parameter Bounds and Concentration}
\author{Christopher D. Long}
\date{6 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
We study Duursma's analogue of the Riemann hypothesis for
$(x^2+(q-1)y^2)^m$, with $m\ge2$ and real $q>0$, $q\ne1$.
For $q>1$ all zeta zeros lie on $|T|=q^{-1/2}$ exactly when
$q\le\beta_m$. A partial sum of the Catalan series determines
$\beta_m$. These endpoints decrease strictly to one, and
$m(\beta_m-1)$ tends to an explicit constant. Above $\beta_m$
exactly two zeros leave the circle. The union of admissible parameters
over all exponents is $[2\sqrt5-4,4+2\sqrt3]\setminus\{1\}$.
A generating function and exact Bernstein certificates give the
lower bound. We prove uniform concentration at one, determine the
complete ranges for the fifth and sixth powers, and correct two
entries in Chinen and Imamura's numerical table.
\end{abstract}
{\small\noindent\textbf{Keywords.} Riemann hypothesis analogue, zeta polynomials, weight enumerators, Catalan numbers, real-rootedness, Bernstein coefficients.\par}

\section{The parameter problem}
Let $m\ge2$ be an integer and let $q>0$, $q\ne1$. The polynomial
\[
 W_{m,q}(x,y)=(x^2+(q-1)y^2)^m
\]
is unchanged by $(x,y)\mapsto (x+(q-1)y,x-y)/\sqrt q$. Its first
nonzero weight is two. In the zeta formalism of Duursma \cite{du},
extended to invariant polynomials as in \cite[pp.~55--56]{ci}, let
$P_{m,q}$ have degree at most $2m-2$ and satisfy
\begin{equation}\label{def}
 [T^{2m-2}]\frac{P_{m,q}(T)(xT+y(1-T))^{2m}}{(1-T)(1-qT)}
 =\frac{W_{m,q}(x,y)-x^{2m}}{q-1}.
\end{equation}
Equating coefficients of $x^{2m-2-j}y^{2+j}$ in order of increasing $j$
gives a triangular system with nonzero diagonal.
Duursma formulated a Riemann hypothesis analogue for self-dual codes
\cite[Definition~4.1]{duRH}. The classical hypothesis places the nontrivial
zeros of $\zeta(s)$ on $\operatorname{Re}s=1/2$. Under $T=q^{-s}$
this line corresponds to $|T|=q^{-1/2}$, since
$|q^{-s}|=q^{-\operatorname{Re}s}$. This equivalence holds on both
sides of $q=1$. Let $\R_m$ consist of the parameters for which
every zero of $P_{m,q}$ lies on this circle. We call this condition
RH and count zeros with multiplicity.

Chinen and Imamura \cite[(1.7), \S\S5--6]{ci} studied how $\R_m$
varies with $m$. They gave low-degree criteria, suggested intervals for
$m=5,6$, and reported numerical ranges of $m$ at six fixed parameters.
The fixed-$m$ neighborhood of one, the classification at $q=2$, and
an inversion of the normalized-weight formula are treated in
\cite[Theorem~C and Proposition~2.1]{old}, in connection with their
Conjectures~6.1--6.3. The inversion follows from the established identity
in \cite[Proposition~2.2]{ky}. Here we study the entire range above one
and ask how far the parameters can extend on either side as $m$ varies.

Set
\[
 \cat_j=\frac{1}{j+1}\binom{2j}{j},\qquad
 H_m(t)=2t\sum_{j=0}^{m-1}\cat_jt^j.
\]
Let $t_m$ be the unique solution of $H_m(t_m)=1$ in $(1/4,1/2)$, whose
existence we prove below, and put $\beta_m=(1/(2t_m)-1)^{-2}$.

\begin{mainthm}\label{upper}
For every $q>1$,
\[
 q\in\R_m \quad\Longleftrightarrow\quad
 P_{m,q}(q^{-1/2})\ge0 \quad\Longleftrightarrow\quad q\le\beta_m .
\]
For $q>\beta_m$ the only off-circle zeros are two simple positive zeros in
$(1/q,1)$, one on each side of $q^{-1/2}$. The endpoints decrease strictly
from $\beta_2=4+2\sqrt3$ to one. If $A$ is the unique positive solution of
\[
 \sum_{k=1}^\infty\frac{A^k}{k!(2k-1)}=1,
\]
then $m(\beta_m-1)\to4A$, where $4A\approx3.41613062639$.
\end{mainthm}

\begin{mainthm}\label{union}
For every $\delta>0$, all sufficiently large $m$ satisfy
$\R_m\subset(1-\delta,1+\delta)$. Moreover,
\[
 \bigcup_{m\ge2}\R_m=\R_2\cup\R_3
 =[2\sqrt5-4,4+2\sqrt3]\setminus\{1\}.
\]
Only $m=3$ attains the lower endpoint. For $m\ge4$ there is no
admissible $q$ in $(0,473/1000]$.
\end{mainthm}

\begin{mainthm}\label{fixed}
For $m=5,6$, $\R_m=[\alpha_m,\beta_m]\setminus\{1\}$, where
$\alpha_m$ is the largest positive zero of the discriminant of the
trace polynomial defined in \eqref{trace}. The fixed-parameter ranges are
\[
\begin{array}{c|cccccc}
q&1/2&4/5&21/20&11/10&3/2&2\\ \hline
m\text{ with }q\in\R_m&3\text{--}5&2\text{--}29&2\text{--}70&
2\text{--}36&2\text{--}8&2\text{--}5 .
\end{array}
\]
\end{mainthm}

Thus the sets concentrate at one even though successive sets need
not be nested. The cases $q=1/2$ and $q=21/20$ correct numerical
observations in \cite[p.~73]{ci}. The row $q=3/2$ concerns only quadratic
powers. We leave open the structure of $\R_m$ below one for arbitrary
$m$ and the monotonicity of the full widths $\sup\R_m-\inf\R_m$.

Theorem~\ref{upper} and the concentration assertion have analytic proofs.
The sharp lower bound in Theorem~\ref{union} and the classifications in
Theorem~\ref{fixed} use exact finite calculations. We give the algorithms
and ranges explicitly and identify the verification data in
Section~\ref{computations}.

\section{Two differential identities}
We use the differential approach of Duursma, Okuda and Chinen
\cite[\S2]{chinen}. Write $P_m=P_{m,q}$, $G=x^2+(q-1)y^2$,
$N=2m-2$, $s=\sqrt q$, $c=1/s$, and
\[
 V(z)=1+2cz+z^2,\quad B=2c[m-(m-1)q],\quad H(z)=1+Bz+z^2.
\]
For a polynomial $f(z)=\sum_{j=0}^d f_j z^j$ set
$\D_d f=\sum_{j=0}^d j!(d-j)! f_j z^j$.

\begin{lemma}\label{transform}
We have
\begin{equation}\label{D}
 P_m(z/s)=\frac{\D_N(V^{m-2}H)(z)}{(2m-1)N!}.
\end{equation}
Consequently $P_m(0)=1/(2m-1)$, and $P_m(z/s)$ is reciprocal of degree $N$.
\end{lemma}
\begin{proof}
Set $a=q-1$ and apply $\partial_y(a\partial_x-\partial_y)$ to
\eqref{def}. Its symbol on the linear form is $-(1-T)(1-qT)$.
It kills $x^{2m}$ and sends $G^m$ to
$-2maG^{m-2}\{G-2(m-1)ay(x-y)\}$. Hence
\[
 [T^N]P_m(T)(xT+y(1-T))^N
 =\frac{G^{m-2}\{G-2(m-1)ay(x-y)\}}{2m-1}.
\]
At $(x,y)=(1+t,t)$ the linear form is $t+T$. Equating coefficients
of $t^j$ divides the right side by $\binom Nj$ to give $[T^j]P_m$.
Rescaling $t=z/s$ yields \eqref{D}. The input is reciprocal with
constant coefficient one, and the factorial weights are symmetric.
\end{proof}

The functional equation here agrees with \cite[(2.1)]{ky}.
The unscaled coefficient calculation also shows that the coefficients
of $P_m$ are polynomials in $q$. Pairing terms equidistant from the
middle gives a real polynomial $F_m=F_{m,q}$ of degree $m-1$ with
leading coefficient $1/(2m-1)$ such that
\begin{equation}\label{trace}
 P_m(T)=T^{m-1}F_m(qT+T^{-1}).
\end{equation}
Indeed the paired powers $(qT)^j+T^{-j}$ are $C_j(X)$ with
$X=qT+T^{-1}$, $C_0=2$, $C_1=X$, $C_j=XC_{j-1}-qC_{j-2}$.
This also gives polynomial dependence of $F_m$ on $q$.
Solving $qT^2-XT+1=0$ shows that RH is equivalent to all trace roots
lying in $[-2s,2s]$. We use $q=0,1$ only for coefficient continuation.

\begin{lemma}\label{rec}
Set $P_1=F_1=F_0=1$. For $m\ge2$,
\begin{equation}\label{P}
\begin{aligned}
(2m-1)(1-2T+qT^2)P_m(T)
={}&2m(q-1)T^2P_{m-1}(T)\\
 &+1-qT-q^mT^{2m-1}+q^mT^{2m}.
\end{aligned}
\end{equation}
In particular $P_m(1)=1$, and for $m\ge1$,
\begin{equation}\label{F}
 (2m-1)(X-2)F_m=2m(q-1)F_{m-1}+C_m-qC_{m-1}.
\end{equation}
\end{lemma}
\begin{proof}
With $a=q-1$, the operator $\partial_x^2+a^{-1}\partial_y^2$
sends $G^m$ to $4m^2G^{m-1}$. Apply it to \eqref{def} and multiply by
$a/(2m)$. The left side is now the coefficient map
\[
 U\longmapsto [T^N]\,U(T)(xT+y(1-T))^N/((1-T)(1-qT))
\]
evaluated at the left side of \eqref{P}. The right side becomes
$2m(G^{m-1}-x^N)+x^N$. By \eqref{def} at $m-1$ the first term is the
image of $2maT^2P_{m-1}$, including $m=2$ by direct substitution.
The image of $1-qT$ is $x^N$, by summing the coefficients of the
$N$th power of the linear form at $T=1$. The map is triangular and
injective modulo $T^{N+1}$, as one sees at $(x,y)=(1+t,t)$.
The difference of the two terms involving $P$ obeys
$U(T)=q^mT^{2m}U(1/(qT))$ by Lemma~\ref{transform}.
This supplies the last two terms of \eqref{P}.
Evaluation at one gives $P_m(1)=1$ by induction. Division by $T^m$
gives \eqref{F}, whose case $m=1$ follows directly.
\end{proof}

\section{The transition above one}
\subsection{A bound of two exceptional zeros}
We recall the zero count of \cite[\S2]{gleason} in the required special
case. A polynomial of degree $d$ is self-inversive if
$f(z)=\omega z^d\overline{f(1/\bar z)}$ for some $|\omega|=1$.

\begin{lemma}
If $f$ is self-inversive with $f(0)\ne0$ and $\D_d f$ has $r$
unit-circle zeros, then $\D_{d+1}((1+uz)f)$ has at least $r+1$ such
zeros for every $|u|=1$.
\end{lemma}
\begin{proof}
With $E=z\,d/dz$ and $R=\D_d f$, the new polynomial is
$(d+1-E)R+uz(1+E)R$ by coefficient comparison. Since $R$ is
self-inversive, write $R(e^{2it})=\kappa e^{idt}h(t)$ with $h$ real,
$\kappa^2=\omega$, and $u=e^{-2i\theta}$. After division by a nonzero
phase the expression becomes
\[
 (d+2)\cos(t-\theta)h(t)+\sin(t-\theta)h'(t)
 =\frac{(\sin^{d+2}(t-\theta)h(t))'}{\sin^{d+1}(t-\theta)} .
\]
The function differentiated vanishes at both ends of
$(\theta,\theta+\pi)$. Rolle's theorem gives a zero in every gap
between consecutive distinct zeros including the boundaries, and a
zero of interior multiplicity $v$ contributes $v-1$ further zeros.
The two boundaries represent one point, where a zero of multiplicity
$v$ retains that multiplicity since its leading coefficient acquires
the factor $d+2+v$ up to sign. This gives the claimed increase.
\end{proof}

For $q>1$ both roots of $V$ have modulus one. Starting with $H$ and
inserting the $2m-4$ linear factors of $V^{m-2}$ preserves
self-inversiveness at each step. Thus \eqref{D} has at most two
off-circle roots. Real coefficients and reciprocity force any such
roots to be one real reciprocal pair, since a nonreal exception would
give four distinct roots.

Using $j!(N-j)!/(N+1)!=\int_0^1t^j(1-t)^{N-j}\,dt$ in \eqref{D} gives,
with $u=t(1-t)$,
\[
 P_m(-c)=\int_0^1(1-(2+2c)u)^{m-2}(1-(2+B)u)\,dt>0,
\]
because $u\le1/4$ and $B<2c<2$. A negative reciprocal pair would give
a negative value at $z=-1$ in \eqref{D}, since the leading coefficient
is positive and all unit-circle roots pair into conjugates, with real
ones of even multiplicity by \eqref{trace}. Thus only a positive pair is
possible, and the same argument at $z=1$ excludes it if $P_m(c)>0$.
If $P_m(c)<0$, the values at $0$ and $1$ give roots on both sides of
$c$. They exhaust the exception bound, so they are simple, and
reciprocity places both in $(1/q,1)$.

\subsection{The Catalan equation}
Put $Y_m=(2m-1)P_m(c)$ and $Z_m=cY_m$. Substitution in \eqref{P} gives
\begin{equation}\label{Y}
 Z_1=c,\qquad Z_m=\frac{m(1+c)}{2m-3}Z_{m-1}-1.
\end{equation}
Divide by $A_m=m!(1+c)^{m-1}/(2m-3)!!$, with $(-1)!!=1$. Telescoping
and using $(2j-3)!!/j!=\cat_{j-1}/2^{j-1}$ gives
\[
 \frac{Z_m}{A_m}
 =c-\sum_{j=2}^m\frac{(2j-3)!!}{j!(1+c)^{j-1}}
 =\frac{1-H_m(t)}{2t},\qquad t=\frac1{2(1+c)}.
\]
At $c=1$ recurrence \eqref{Y} gives $Z_m=2m-1$, so $H_m(1/4)<1$.
Also $H_m(1/2)\ge3/2$. Strict increase in $t>0$ gives the unique
$t_m$, and $t$ increases with $q$. Thus $P_m(c)$ is positive below
$\beta_m$, zero there, and negative above it, for $q>1$.
At equality the limit from below in \eqref{D} has all roots on the
unit circle by continuity, since degree and leading coefficient are
fixed. This proves the equivalences in Theorem~\ref{upper}.

The extra positive term of $H_{m+1}$ makes $t_{m+1}<t_m$.
For fixed $t>1/4$ the ratio of consecutive Catalan terms tends to
$4t>1$, hence $H_m(t)\to\infty$. Thus $t_m\downarrow1/4$ and
$\beta_m\downarrow1$. Solving $Z_2=2c^2+2c-1=0$ gives the stated
first endpoint.

\subsection{The scale of the transition}
Write $w_j=\cat_j/4^j$. The Catalan ratio gives
$w_j=2(j+1)w_j-2(j+2)w_{j+1}$, so by Stirling's formula
\[
 w_j\sim\pi^{-1/2}j^{-3/2},\qquad
 \sum_{j=m}^\infty w_j=2(m+1)w_m.
\]
For fixed $a\ge0$ we obtain
\begin{align*}
 2\sqrt m\left(H_m\left(\frac{1+a/m}{4}\right)-1\right)
 &=\sqrt m\sum_{j<m}w_j\{(1+a/m)^{j+1}-1\}
   -2\sqrt m(m+1)w_m\\
 &\longrightarrow\frac1{\sqrt\pi}
 \left(\int_0^1\frac{e^{ax}-1}{x^{3/2}}\,dx-2\right).
\end{align*}
Indeed $w_j=O((j+1)^{-3/2})$ and the expression in braces is
$O_a((j+1)/m)$, so $j<\delta m$ contributes
$O_a(\sqrt\delta+m^{-1/2})$. The remaining sum is an ordinary
Riemann sum away from zero. Termwise integration gives
$2\sum_{k\ge1}a^k/(k!(2k-1))$ for the integral. It increases
continuously from zero to infinity. Taking $a$ on either side of $A$
and using monotonicity gives $a_m=m(4t_m-1)\to A$. Now
\[
 m(\beta_m-1)=\frac{4a_m}{(1-a_m/m)^2}\longrightarrow4A .
\]
This completes Theorem~\ref{upper}. Equivalently, if $M(q)$ is the
largest admissible exponent for $1<q\le\beta_2$, then
$(q-1)M(q)\to4A$ as $q\downarrow1$, by
$\beta_{M(q)}\ge q>\beta_{M(q)+1}$.

\section{Nonreal trace roots below one}\label{pole}
For $0<q<1$, the roots of $V$ are real and have unequal moduli.
We instead test whether $F_m$ has only real roots. For any nonconstant
real polynomial $F$ with real roots $\xi$, counted with multiplicity,
and any $X$ in the upper half-plane,
\[
 \im\frac{F'(X)}{F(X)}
 =-(\im X)\sum_\xi |X-\xi|^{-2}<0 .
\]
Thus a single point with
\begin{equation}\label{witness}
 \im\bigl(F_m'(X)\overline{F_m(X)}\bigr)>0
\end{equation}
disproves RH. All derivatives in this section are taken in $X$ at fixed $q$.

\subsection{A pole and two square roots}
Put $a=1-q$, $d=2-X$, $b=a/d$, $\chi=1+q-X$ and let $\alpha,\beta$
be the roots of $u^2-Xu+q=0$. Define
\[
 c_m=4^{-m}\binom{2m}{m},\qquad h_j=\frac{c_j}{2j-1}\ (j\ge1),
 \qquad G_m=c_m F_m,\qquad D_j=C_j-qC_{j-1}.
\]
Since $C_j=\alpha^j+\beta^j$, we have
$D_j=(1-\beta)\alpha^j+(1-\alpha)\beta^j$.
Equation \eqref{F} becomes $G_m=bG_{m-1}-h_mD_m/d$, $G_0=1$.
Using $\sum_{j\ge1}h_jt^j=1-\sqrt{1-t}$ gives
\begin{equation}\label{gf}
 \sum_{m\ge0}G_m t^m=
 \frac{(1-\beta)\sqrt{1-\alpha t}+(1-\alpha)\sqrt{1-\beta t}}
 {d-at}.
\end{equation}

Suppose $r=\max(|\alpha|,|\beta|)<\min(1,|b|)$ and put
$\lambda=r/|b|$, $\Delta=|\alpha-\beta|>0$. At $t=1/b$,
$1-\alpha/b=(1-\alpha)^2/a$, and similarly for $\beta$.
Because $|\alpha/b|<1$ and $\Re(1-\alpha)>0$, the square root with
Taylor value one at zero equals $(1-\alpha)/\sqrt a$ there.
The pole coefficient in \eqref{gf}, relative to $(1-bt)^{-1}$, is
$U=2\chi/(\sqrt a\,d)$. Subtracting the convergent infinite sum from
the iterated recurrence gives
\begin{equation}\label{error}
 G_m=Ub^m+E_m,\qquad E_m=\frac{b^m}{d}\sum_{j>m} h_j D_j b^{-j}.
\end{equation}
We have $r\ge\sqrt q\ge q$, so
$|D_j|\le4r^j$ and $|D_j'|\le4jr^j/\Delta$ by differentiating the
power sums using $\alpha'=\alpha/(\alpha-\beta)$ and
$\beta'=-\beta/(\alpha-\beta)$. As $h_j\le1/(2j-1)$ and $jh_j\le1$,
\begin{equation}\label{bounds}
\begin{aligned}
 \frac{|E_m|}{|Ub^m|}&\le K\frac{\lambda^{m+1}}{2m+1}=:e_0,
 &K&=\frac{4}{|d||U|(1-\lambda)},\\
 \frac{|E_m'|}{|Ub^m|}&\le K\left(\frac1{|d|}+\frac1\Delta\right)
 \lambda^{m+1}=:e_1 .
\end{aligned}
\end{equation}
Indeed the series is locally uniformly convergent under the strict
inequalities, and differentiating $D_j b^{m-j}/d$ replaces $D_j$ by
$D_j'+(m-j+1)D_j/d$, with $|m-j+1|\le j$ in the tail.

The logarithmic derivative of $Ub^m$ is $L_m=(m+1)/d-1/\chi$. If
$e_0<1$, then $G_m(X)\ne0$ and
\begin{equation}\label{log}
 \left|\frac{F_m'}{F_m}-L_m\right|
 \le\frac{e_1+|L_m|e_0}{1-e_0},\qquad
 \im L_m=(\im X)\left(\frac{m+1}{|d|^2}-\frac1{|\chi|^2}\right).
\end{equation}
It suffices that the error bound be smaller than $\im L_m$.

\subsection{Uniform concentration}
Fix $0<\delta<1$, $S=\sqrt{1-\delta}$ and $0<s=\sqrt q\le S$.
Set $X=2s+i\varepsilon$. The quadratic formula gives
\begin{equation}\label{radius}
 r\le s+\frac\varepsilon2+\frac12\sqrt{4s\varepsilon+\varepsilon^2},
 \qquad
 |b|=\frac{1+s}{2}\left(1+\frac{\varepsilon^2}{4(1-s)^2}\right)^{-1/2}.
\end{equation}
At $\varepsilon=0$ the gap $|b|-r$ is at least $(1-S)/2$.
By compactness on $0\le s\le S$, a fixed sufficiently small
$\varepsilon>0$ gives $r<1$ and $\lambda\le\lambda_*<1$ throughout.
Now $\Delta=\sqrt{|4is\varepsilon-\varepsilon^2|}\ge\varepsilon$,
and $|d|,|\chi|,|U|$ have positive uniform lower bounds.
The error in \eqref{log} tends uniformly to zero because
$|L_m|=O_\delta(m)$, whereas
\[
 \im L_m\ge\varepsilon\left(\frac{m+1}{4+\varepsilon^2}
                 -\frac1{(1-S)^4}\right).
\]
Thus \eqref{witness} holds for all sufficiently large $m$ uniformly on
$0<q\le1-\delta$. Together with Theorem~\ref{upper} this proves
concentration. The sets are nonempty on both sides of one by
\cite[Theorem~C(i)]{old}.

\subsection{Three explicit ranges}\label{tails}
For the sharp bound and the two fixed parameters below one we need
effective starting indices. The three columns in the table give the
point $X$ and bounds sufficient in \eqref{bounds} and \eqref{log}.
All decimal entries in this paper's tables stand for exact rationals.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
$q$ & $(0,49/100]$ & $1/2$ & $4/5$\\
\midrule
$X$ & $2s+10^{-4}i$ & $1.414213+10^{-4}i$ & $1.788854+10^{-5}i$\\
range of $|d|$ & $[3/5,201/100]$ & $[1/2,3/5]$ & $[1/5,11/50]$\\
lower bound for $|\chi|$ & $9/100$ & $1/12$ & $11/1000$\\
upper bound for $r$ & $s+9/1000$ & $18/25$ & $9/10$\\
lower bound for $|b|$ & $999(1+s)/2000$ & $17/20$ & $47/50$\\
lower bound for $\Delta$ & $1/10000$ & $1/60$ & $1/200$\\
lower bound for $|U|$ & $2/25$ & $2/5$ & $1/5$\\
upper bound $\gamma$ for $\lambda$ & $17/20$ & $72/85$ & $45/47$\\
\midrule
$K_0$ & $5000/9$ & $1700/13$ & $2350$\\
$K_1$ & $(5000/9)(30005/3)$ & $105400/13$ & $481750$\\
upper bound $L^+$ for $|L_m|$ & $(15m+115)/9$ & $2m+14$ & $5m+105$\\
lower bound $L^-$ for $\im L_m$ & $(9m-391)/450000$ & $(25m-1271)/90000$ & $(m-399)/4840$\\
first exponent $M$ & 140 & 100 & 450\\
\bottomrule
\end{tabular}
\end{center}

For the first column use \eqref{radius} with $s\le7/10$ and
$\varepsilon=10^{-4}$. The ratio $(s+9/1000)/(1+s)$ increases in
$s$, giving the stated $\gamma$. With $v=1-s$,
\[
 \frac{|d|^2}{|\chi|^2}
 =\frac{4v^2+\varepsilon^2}{v^4+\varepsilon^2}
 \le\frac4{v^2}\le\frac{400}9,\qquad |d|^2<5.
\]
This yields $L^-$ for $m\ge M$. For the other columns use
$r\le(|X|+\Delta)/2$. Upper bounds for $(|X|,\Delta)$ are
$(283/200,17/1000)$ and $(179/100,1/100)$ respectively, checked by
squaring and using $|\im(X^2-4q)|\le\Delta^2\le
|\Re(X^2-4q)|+|\im(X^2-4q)|$. The lower bounds for $\Delta$ use
the left inequality. The remaining bounds follow by substitution in
the definitions and \eqref{log}.

In each column put $u_0=K_0\gamma^{m+1}/(2m+1)$ and
$u_1=K_1\gamma^{m+1}$. The first part of the table gives
$e_0\le u_0$ and $e_1\le u_1$. Direct rational substitution at the
listed $m=M$ gives
\[
 u_0<1/2,\qquad u_1+L^+u_0<L^-(1-u_0).
\]
These comparisons require only integer powers and positive denominator
clearing. They persist since $L^+/(2m+1)$ decreases in each column
while $L^-$ is positive and increasing. This proves \eqref{witness}
for every $m\ge M$ in each range.

\section{The sharp lower endpoint}\label{lower}
\subsection{A certificate for a continuum of parameters}
It remains to exclude $4\le m<140$ throughout $0<q\le473/1000$.
For a point $X=Z/D$, $Z\in\mathbb Z[i]$, $\im Z>0$, $D$ a positive
integer, form the polynomials in $q$
\[
 K_m=(2m-1)!!D^{m-1}F_m(Z/D),\qquad
 J_m=(2m-1)!!D^{m-2}F_m'(Z/D).
\]
Here the double factorial runs over odd integers. Write
$\widetilde C_j=D^jC_j(Z/D)$, with initial terms $2,Z$ and recurrence
$\widetilde C_j=Z\widetilde C_{j-1}-qD^2\widetilde C_{j-2}$.
Starting with $K_1=1$, $J_1=0$, use \eqref{F} in the form
\begin{equation}\label{gauss}
 (Z-2D)K_m=2m(q-1)D^2K_{m-1}
 +(2m-3)!!(\widetilde C_m-qD\widetilde C_{m-1}).
\end{equation}
Differentiation in $Z$ gives the recurrence for $J_m$ with left side
$K_m+(Z-2D)J_m$. All divisions by $Z-2D$ are checked exactly in the
Gaussian integers, coefficient by coefficient. The sign in
\eqref{witness} is exactly that of
\[
 Q_{m,X}(q)=\im(J_m\overline{K_m}),
\]
since the scaling factor is $((2m-1)!!)^2D^{2m-3}>0$ and conjugation
acts only on the coefficients.

The data file \texttt{quadratic-power-lower-certificates.json} in
\cite{data} assigns a point $X$ to each of 763 closed rational
intervals, grouped by exponent. For each interval $[l,r]$, remove
positive content from $Q_{m,X}$ to obtain $p$ of degree $n$. Compute
\[
 p(l+(r-l)t)=\sum_{j=0}^n a_jt^j,\qquad
 b_i=\sum_{j=0}^i a_j\binom ij\big/\binom nj.
\]
Expanding the binomial identity for $t^j(t+1-t)^{n-j}$ yields
$p(l+(r-l)t)=\sum_{i=0}^n b_i\binom ni t^i(1-t)^{n-i}$.
The basis polynomials are nonnegative and sum to one on $[0,1]$.
Thus strict positivity of each $b_i$ suffices, including at the endpoints.

The exact calculation checks all $56\,894$ coefficients are positive,
using 102 distinct points. For each of the 136 exponents it also
checks that the ordered intervals start at zero, meet without gaps and
end at $473/1000$. The first column of Section~\ref{tails} covers every
larger exponent. This proves the exclusion for all $m\ge4$. The value
zero only closes the certificate intervals.

\subsection{The powers that attain the endpoints}
Equation \eqref{F} gives
\[
 3F_2=X+2-q,\qquad 5F_3=X^2+(2-q)X+2-3q.
\]
These low genera were studied in \cite[\S5]{ci}. The first trace gives
$\R_2=[4-2\sqrt3,4+2\sqrt3]\setminus\{1\}$. The monic polynomial
$5F_3$ has discriminant $q^2+8q-4$.
Set $q_*=2\sqrt5-4$. For $q_*\le q<1$, $s>2/3$, so the vertex
$(q-2)/2$ is strictly inside $[-2s,2s]$. Its value in $5F_3$ is
nonpositive. At $2s$ the value is $2+s^2+4s-2s^3>0$, and at $-2s$
it is $h(s)=2s^3+s^2-4s+2$, with $h(2/3)=10/27$ and
$h'(s)=2(s+1)(3s-2)$. Both trace roots therefore lie in the interval,
including the double root at $q_*$. Below $q_*$ they are nonreal.
Since $4/9<q_*<473/1000<4-2\sqrt3$, the exclusion just proved and
Theorem~\ref{upper} give all of Theorem~\ref{union}.

\section{Intervals and fixed-parameter cutoffs}
\subsection{Powers five and six}
For $m=5,6$ set
\[
 D_m^*(q)=\operatorname{disc}_X(F_{m,q}),\qquad
 E_m^*(q)=\operatorname{Res}_X(F_{m,q},X^2-4q).
\]
These definitions with \eqref{F} specify the algebraic endpoints without
large expanded coefficients. In the notation of \cite[pp.~72, 74]{ci}
the quartic (5.7) and the proposed quintic are respectively
$63F_{5,q}(-X)$ and $-231F_{6,q}(-X)$, as follows by \eqref{F}.
Reflection and constant factors leave root counts in the symmetric interval
unchanged and do not alter the parameter zeros of $D_m^*,E_m^*$.

The following table isolates all positive zeros of the two polynomials
for each $m$, in increasing order. Each entry $(a,b)$ denotes
$(a/10^4,b/10^4)$. The letters identify discriminant and resultant
zeros, respectively.
\begin{center}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$m$&First&Second&Third&Fourth\\
\midrule
5 & $D(3289,3290)$ & $D(4929,4930)$ & $E(20436,20437)$ & ---\\
6 & $E(2832,2833)$ & $D(3272,3273)$ & $D(5157,5158)$ & $E(18045,18046)$\\
\bottomrule
\end{tabular}
\end{center}
For clarity, the exact root counts on the complementary open intervals
of the positive half-line are given below. In each row the lists are
ordered from left to right. We use the coefficient continuation at one.
\begin{center}
\small
\begin{tabular}{@{}clcc@{}}
\toprule
$m$ & Sample $q$ & Real roots & Roots in $[-2\sqrt q,2\sqrt q]$\\
\midrule
5 & $1/4,\ 9/25,\ 9/16,\ 9/4$ & $0,2,4,4$ & $0,2,4,3$\\
6 & $1/4,\ 121/400,\ 9/25,\ 9/16,\ 9/4$ & $1,1,3,5,5$ & $0,1,3,5,4$\\
\bottomrule
\end{tabular}
\end{center}

Here is a reproducible calculation for the tables. Compute the
discriminant and resultant from the trace recurrence, then count each
polynomial's distinct positive zeros by Sturm's theorem. For a polynomial
$p$, start with $p,p'$ and append negatives of successive remainders
until division is exact. Use the drop in sign variations, discarding zero
entries, at the two bounds. At infinity use the leading term. The counts
on $(0,\infty)$ for $(D_m^*,E_m^*)$ are $(2,1)$ and $(2,2)$,
respectively, with one root in each listed interval of its type.
The endpoints are nonzeros. The positive roots are simple and disjoint,
as checked by polynomial gcd and isolation. Applying the same count to
$F_m$ at the rational-square samples gives the second table.

There can be no change within a cell since the leading coefficient
is fixed and neither a collision nor an endpoint crossing occurs.
The cell with all roots in the interval retains this property at both
ends by continuity. To exclude isolated admissible parameters, note
that a simple discriminant zero permits only one double root. Indeed
two double roots or a root of order at least three make the Sylvester
matrix of $F_m,F_m'$ have nullity at least two, so all first cofactors
vanish and its determinant has zero derivative. At the smaller
discriminant zero in each row, the cell on the left has at least four
nonreal roots, so at least two remain nonreal at the collision. At the
smallest resultant zero for $m=6$ the roots are simple and four remain
nonreal. Thus the admissible interval starts at the larger discriminant
zero and ends at the largest resultant zero, which equals $\beta_m$ by
Theorem~\ref{upper}.

\subsection{The six fixed parameters}
For $q>1$ it suffices to evaluate $Y_m$ at two consecutive exponents.
The open intervals in the table enclose $1000Y_m$.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$q$ & $M$ & $1000Y_M$ & $1000Y_{M+1}$\\
\midrule
$2$ & 5 & $(191,192)$ & $(-1196,-1195)$\\
$3/2$ & 8 & $(714,715)$ & $(-447,-446)$\\
$11/10$ & 36 & $(25,26)$ & $(-1023,-1022)$\\
$21/20$ & 70 & $(200,201)$ & $(-823,-822)$\\
\bottomrule
\end{tabular}
\end{center}
To obtain these bounds, start at $(a,b)=(1,0)$ representing
$Y_1=a+b\sqrt q$. For $j=2,\dots,M+1$ replace the pair simultaneously by
\[
 \left(\frac{j(a+b)}{2j-3},
       \frac{j(a/q+b)}{2j-3}-1\right)
\]
by \eqref{Y}. Compare against rational bounds by squaring when the
terms have opposite signs. Theorem~\ref{upper} and strict decrease
then prove the four cutoffs. In particular the exponent 71 at $q=21/20$
in \cite[p.~73]{ci} fails.

For $q=1/2$, $P_2=(T+1)(T+2)/6$ gives the other correction to that
table. Sturm counts for $F_m$ give $m-1$ distinct roots in
$[-2\sqrt q,2\sqrt q]$ for each of $m=3,4,5$ at $q=1/2$ and
$m=2,\ldots,29$ at $q=4/5$. These counts use \eqref{F} and the
same remainder procedure as above, evaluating endpoint signs in
$\mathbb Q(\sqrt q)$.

The table below supplies all 514 remaining finite exclusions before the
analytic bounds in Section~\ref{tails} apply. Each entry $Z$ specifies
$X=Z/D$. For every indicated integer $m$ direct iteration of
\eqref{gauss} and its derivative gives $\im(J_m\overline{K_m})>0$.
All steps use Gaussian integers, since $qD$ is integral and each
division is checked for zero remainder.
\begin{center}
\small
\begin{tabular}{@{}cr@{\qquad\qquad}cl@{}}
\toprule
\multicolumn{2}{c}{$q=1/2,\ D=1000$} & \multicolumn{2}{c}{$q=4/5,\ D=10000$}\\
\cmidrule(r){1-2}\cmidrule(l){3-4}
$Z$ & $m$ & $Z$ & $m$\\
\midrule
$500+20i$ & 6 & $17385+5i$ & 30--34\\
$854+40i$ & 7--9 & $17555+5i$ & 35--48\\
$926+40i$ & 10 & $17715+20i$ & 49--71 and 95--118\\
$1164+80i$ & 11--16 & $17790+20i$ & 72--94 and 128--449\\
$1304+20i$ & 17--99 & $17720+60i$ & 119--127\\
\bottomrule
\end{tabular}
\end{center}
These witnesses and the tails starting at 100 and 450 prove the two
remaining cutoffs by \eqref{witness}. This completes Theorem~\ref{fixed}.

\section{Verification and reproducibility}\label{computations}
Use the directory \texttt{research/further-conjectures} at the fixed
revision in \cite{data}. Run the files below with Python, assertions
enabled, SymPy 1.14.0 \cite{sympy} and python-flint 0.9.0 \cite{flint}.
Each filename begins with \texttt{verify\_quadratic\_power\_}.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Suffix and arguments & Purpose\\
\midrule
\texttt{global\_envelope.py} & Bernstein certificates and uniform tail\\
\texttt{intervals.py} & Critical parameters and sample counts\\
\verb|thresholds.py --small-q| & Fixed-parameter Sturm counts, including $q<1$\\
\texttt{small\_q.py} & Gaussian witnesses and both fixed-parameter tails\\
\texttt{upper\_classification.py} & Transform, endpoint signs and limiting constant\\
\texttt{upper\_envelope.py} & Catalan formula and normalization\\
\bottomrule
\end{tabular}
\end{center}
For example, the first record in the data file gives
$m=4$, $[l,r]=[0,6149/100000]$, and $X=(-125+128i)/200$.
Each record consists of $m$, two numerator--denominator pairs for
the bounds, then $\Re Z$, $\im Z$ and $D$ in the notation of
\eqref{gauss}. The first program reads the adjacent JSON file described in
Section~\ref{lower} and imports the defining zeta construction from
the fifth program. It recomputes the Bernstein coefficients, clearing
only positive denominators. The last two programs audit the analytic
argument above one. In particular the displayed approximation to $4A$
can be checked by summing the first 30 terms at rational bounds for $A$
in $(0,1)$ and bounding the remaining positive series by its first
omitted term times $32/31$. The interval and fixed-parameter calculations
and the finite cover below one are parts of the proofs.
No floating-point root location is used as a premise.

\paragraph{AI assistance.}
OpenAI ChatGPT and Codex were used under the direction of Christopher
D. Long to develop arguments, prepare the manuscript and verification
programs, and check the mathematics, computations and references.


\clearpage
\begin{thebibliography}{99}
\small\raggedright
\bibitem{chinen}
K. Chinen, \emph{On Some Families of Certain Divisible Polynomials and Their Zeta Functions}, \href{https://doi.org/10.3836/tjm/1502179317}{Tokyo J. Math. \textbf{43} (2020), no.~1, 1--23}. Preprint version, \emph{On some families of divisible formal weight enumerators and their zeta functions}, \href{https://arxiv.org/abs/1709.03396v1}{arXiv:1709.03396v1} (2017). Numbering follows the preprint.
\bibitem{ci}
K. Chinen and Y. Imamura, \emph{On the Riemann hypothesis for self-dual
weight enumerators of genera three and four}, \href{https://doi.org/10.55937/sut/1622825731}{SUT J. Math. \textbf{57} (2021), no.~1, 55--75}.
\href{https://www.rs.tus.ac.jp/sutjmath/_userdata/57-1/04-chinen-imamura.pdf}
{Publisher PDF}.
\bibitem{du}
I. Duursma, \emph{From weight enumerators to zeta functions},
Discrete Appl. Math. \textbf{111} (2001), nos.~1--2, 55--73.
\href{https://doi.org/10.1016/S0166-218X(00)00344-9}{doi:10.1016/S0166-218X(00)00344-9}.
\bibitem{ky}
N. Kaneko and M. Yamagishi, \emph{On the Riemann hypothesis for a
certain family of formal weight enumerators}, Kyushu J. Math.
\textbf{76} (2022), no.~2, 441--450.
\href{https://doi.org/10.2206/kyushujm.76.441}{doi:10.2206/kyushujm.76.441}.
\bibitem{gleason}
C. D. Long (contributor), \emph{Duursma's Riemann hypothesis for
extremal weight enumerators in the four classical Gleason rings},
\href{https://hexagonmath.org/abs/2612.00495v1}{Hexagon preprint 2612.00495v1} (2026).
\bibitem{old}
C. D. Long (contributor), \emph{Riemann hypotheses for formal weight
enumerators: conjectures of Chinen and Chinen--Imamura},
\href{https://hexagonmath.org/abs/2612.00543v1}{Hexagon preprint 2612.00543v1} (2026).
\bibitem{data}
C. D. Long, \emph{Chinen's zeta conjectures for weight enumerators},
\href{https://github.com/long-mathematics/chinen-zeta-conjectures/tree/e1e09bd704b4df31d8a007b358d588b48287a9a4/research/further-conjectures}
{verification programs and certificates}, GitHub revision
\texttt{e1e09bd704b4df31d8a007b358d588b48287a9a4} (2026).
\bibitem{sympy}
A. Meurer et al., \emph{SymPy: symbolic computing in Python}, PeerJ
Comput. Sci. \textbf{3} (2017), e103.
\href{https://doi.org/10.7717/peerj-cs.103}{doi:10.7717/peerj-cs.103}.
\bibitem{flint}
The python-flint developers, \emph{python-flint}, version 0.9.0 (2026).
\href{https://pypi.org/project/python-flint/0.9.0/}{Official package record}.

\bibitem{duRH}
I. Duursma, \emph{A Riemann hypothesis analogue for self-dual codes},
in \emph{Codes and Association Schemes}, DIMACS Ser. Discrete Math.
Theoret. Comput. Sci. \textbf{56}, Amer. Math. Soc., 2001, 115--124.
\href{https://doi.org/10.1090/dimacs/056/09}{doi:10.1090/dimacs/056/09}.
\end{thebibliography}
\end{document}